\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage[textwidth=155mm,textheight=242mm,headheight=15pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,array,tabularx,fancyhdr}
\usepackage{tikz}
\usepackage[font=small,labelfont=bf,labelsep=period,hypcap=false]{caption}
\usepackage{xurl,hyperref,bookmark}
\definecolor{ink}{RGB}{23,52,74}
\definecolor{sea}{RGB}{7,91,96}
\definecolor{rust}{RGB}{155,63,17}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdftitle={The equality case of Vígh’s chord conjecture in Lean},
 pdfauthor={Yoshiki Fukuoka},pdfsubject={Convex geometry and formal proof},
 pdfkeywords={convex polygons, chord quadrilaterals, equality cases, Lean 4}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\chq}{q_{\mathrm{ch}}}
\newcommand{\area}[1]{\lvert#1\rvert}
\newcommand{\code}[1]{\textnormal{\small\ttfamily #1}}
\newcommand{\source}[1]{\par\smallskip\noindent{\small\color{sea}\textit{Lean references.} #1\par}}
\DeclareMathOperator{\conv}{conv}
\def\artifactdoi{10.5281/zenodo.25653591}
\newcommand{\artifactname}{\texttt{VighChord-Lean-1.0.zip}}
\newcommand{\proofhash}{\texttt{737b186451532b1f4aee990607697eff}\allowbreak\texttt{e1b8cb9daeee271ea089cb07fe0c0fff}}
\newcommand{\pentdraw}{
\coordinate(O) at (0,1);
\coordinate(A) at (-.95105652,.30901699);
\coordinate(B) at (-.58778525,-.80901699);
\coordinate(C) at (.58778525,-.80901699);
\coordinate(D) at (.95105652,.30901699);
\coordinate(U) at (-1.1755705,1);
\coordinate(V) at (1.1755705,1);
\fill[orange!19] (U)--(B)--(C)--(V)--cycle;
\fill[teal!12] (O)--(A)--(B)--(C)--(D)--cycle;
\draw[sea,line width=1.12pt] (O)--(A)--(B)--(C)--(D)--cycle;
\draw[ink,line width=.88pt] (U)--(B)--(C)--(V)--cycle;
\draw[rust,dashed,line width=.87pt] (A)--(D);
\draw[rust,line width=1.1pt] (U)--(V);
\foreach \p in {O,A,B,C,D} \fill[ink] (\p) circle[radius=.024];
}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}The equality case of V\'igh's chord conjecture in Lean\par}
\vspace{9pt}
{\large Yoshiki Fukuoka\par}
\vspace{4pt}
{\small 26 December 2026\par}
\end{center}
\begin{abstract}
We formalize the equality case of V\'igh's chord conjecture for all finite
convex polygons in Lean 4. The least area of a chord-parallel enclosure,
divided by the polygon area, is $3/\sqrt5$ exactly for nonsingular affine
images of a regular pentagon. The main step is to produce a strictly
smaller enclosure whenever the polygon has more than five vertices.
We adapt Heddon's geometric reductions and reuse six arithmetic inputs
with unchanged project dependencies. Lyu's contemporaneous preprint
states the same classification as part of a wider rigidity and stability
result. The contribution here is a checked Lean proof of the polygonal
classification.
\end{abstract}

\section{The equality question}
Let $S\subset\R^2$ be finite with at least three points, each outside the
convex hull of the others. Put $P=\conv S$ and $H=\area{P}$, where bars
denote area. A chord joins two distinct vertices, including adjacent ones.
An admissible enclosure is a bounded intersection of four closed
half-planes containing $P$, each boundary parallel to a chord.
Redundant constraints are allowed. Write $\chq(P)$ for the infimum of
the areas of such enclosures and $r=3/\sqrt5$.

\begin{theorem}\label{thm:main}
Every such $P$ has an admissible enclosure of area at most $rH$, and
\[
 \frac{\chq(P)}{H}=r
 \quad\Longleftrightarrow\quad
 P\ \text{is an invertible affine image of a regular pentagon}.
\]
For every other $P$ there is an admissible enclosure of area strictly
less than $rH$. In particular this strict improvement holds for every
polygon with at least six vertices.
\end{theorem}
\begin{center}
\begin{tikzpicture}[font=\small]
\begin{scope}[scale=1.5]
\pentdraw
\node[above] at (O) {$O$};\node[left] at (A) {$A$};
\node[below] at (B) {$B$};\node[below] at (C) {$C$};
\node[right] at (D) {$D$};
\node[above left] at (U) {$A'$};\node[above right] at (V) {$D'$};
\end{scope}
\draw[->,ink,semithick] (2.65,.12)--(4.6,.12) node[midway,above] {$T$};
\begin{scope}[shift={(7.9,.06)},xscale=1.96,yscale=1.22,xslant=.39]
\pentdraw
\end{scope}
\end{tikzpicture}
\captionof{figure}{An optimal enclosure and its affine image. The upper
support through $O$ is parallel to the diagonal $AD$. The other three
supports follow $AB,BC,CD$. Both areas scale by the same factor under $T$.}
\label{fig:pent}
\end{center}
\paragraph{Sharpness versus attainment.}
For a fixed $n>5$ the ratio still approaches $r$. Add $n-5$ distinct
points on the circumcircle of a regular pentagon, all tending to one
vertex. Their convex hull with the pentagon has $n$ vertices and area
tending to the pentagon area. Every enclosure contains the pentagon,
so even without the chord restriction its area is at least $r$ times
the pentagon area \cite[Proposition 1.6]{H}. Theorem~\ref{thm:main}
shows that this supremum is never attained by an $n$-gon.

\medskip
\noindent{\small\textbf{Keywords.} Convex polygons, chord quadrilaterals, Lean 4.
\qquad \textbf{MSC 2020.} 52A10, 52A40.}

\newpage
\section{Statement, attribution and reduction}
V\'igh proposed the chord condition in Conjecture~2.2 of \cite{V}.
If one drops the condition on directions, more enclosures become
available. Thus a strict improvement in the unrestricted problem need
not supply a chord-parallel enclosure. This distinction separates the
present theorem from the author's earlier work~\cite{F}, from which we
reuse geometric lemmas and the regular pentagon model.

Hong, Ismailescu, Kwak and Park~\cite{HIKP} treated pentagons
(see also \cite[Corollary 3.2]{V}). Schubr~\cite{S} proved local
stability around the affine-regular pentagons and addressed several
classes of hexagons. Heddon~\cite{H,HC} proved the global chord
inequality in Lean. His hexagon estimate already gives strictness for
genuine hexagons~\cite[Theorem 2.6]{H}. The general equality
classification was left open in that work.

\paragraph{Concurrent work.}
Lyu~\cite[Theorem 1]{L} gives a computer-assisted argument for both
the chord and the unrestricted equality statements, with further
uniform deficit and stability results. Lyu describes the scope of the
supporting Lean lemmas in \cite[Section 6]{L}. The present development
proves the chord statement from the polygon hypotheses, without
assuming that argument, and makes no claim of priority. It does not
formalize the global stability assertions of~\cite{L}.

\paragraph{What the formal statement measures.}
For $n_i\in\R^2\setminus\{0\}$ and $b_i\in\R$, set
\[
 Q=\bigcap_{i=1}^4\{z:\langle n_i,z\rangle\le b_i\}.
\]
Require $P\subseteq Q$ and, separately for each $i$, distinct
$p_i,q_i\in S$ with $\langle n_i,p_i-q_i\rangle=0$. Let $\mathcal B$
be the set of real budgets $t$ admitting such a $Q$ of area at most $t$.
The theorem proves $H>0$, nonemptiness and a lower bound for
$\mathcal B$, and $rH\in\mathcal B$. In Lean the area bound uses
extended nonnegative reals. A nonpositive budget would force $H=0$
by monotonicity, so truncation of negative inputs introduces no cases.
Finite area forces boundedness since $Q$ contains a disk.

The formal value is $\inf\mathcal B$. Since $rH$ is feasible,
$\inf\mathcal B=rH$ is equivalent to $rH$ being its least element.
One can also see geometrically why the minimum exists. For each
admissible choice of directions, translate all four lines to supports
of $P$. This only shrinks the enclosure. There are finitely many choices
of oriented chord normals up to positive rescaling. The Lean statement
does not need this general attainment argument.

\paragraph{The reduction.}
Let $F$ be the maximum area of the convex hull of five points of $P$,
allowing repetitions. For at least five vertices, a maximizing
pentagon may be chosen on vertices. For at most five, $F=H$.
For more than five, a pentagon on vertices omits an extreme point and
has strictly smaller area. Hence the parameter
\[
 s=(H-F)/F
\]
is positive precisely in the last case. The following sections explain
the formal proof by separating $s=0$, $0<s\le 1/25$,
$1/25\le s\le43/200$, and $s\ge43/200$.
\source{GoalM, StrictCuts, StrictOriginal, JoinPeak, FiveVertices and FinalM.
The local name \code{regularImage} uses the five points at angles $2\pi j/5$.}

\newpage
\section{The five-vertex case}\label{sec:five}
With three or four vertices one may take $P$ itself. For a pentagon
write $O,A,B,C,D$ in cyclic order, as in Figure~\ref{fig:pent}. Its
ears are the triangles cut off by deleting one vertex. Divide each
ear area by the pentagon area and denote the results in order by
$m,x,u,v,y$, choosing $O$ to minimize the ear area. We give the
algebra behind the rigidity test used in the formalization.

The normalized ear identity and the area ratio of the enclosure
$A'BCD'$ in Figure~\ref{fig:pent} are
\begin{align}
 m+x+u+v+y-(mx+xu+uv+vy+ym)&=1, \label{ear}\\
 p&=1+m\left(\frac{y}{1-m-u}+\frac{x}{1-m-v}\right). \label{pivot}
\end{align}
The first follows from the signed triangle areas of a pentagon. For
the second, extend $BA$ and $CD$ to the line through $O$ parallel to
$AD$. The extension factors relative to $AB$ and $CD$ are
$m/(1-m-v)$ and $m/(1-m-u)$, respectively
\cite[Lemma 2.3]{H}. The sum of two nonadjacent ears is strictly
smaller than the area of the pentagon because the remaining triangle
has positive area. This gives the positive denominators below.

\begin{lemma}\label{lem:pivot}
Put $d=(5-\sqrt5)/10$ and $G(z)=2z(1-2z)/(1-z)$. Then
\[
 m\le d,\qquad
 p\le 1+G(m)-\frac{m^2(x-m+y-m)}{(1-m)^2}\le r.
\]
If $p=r$, all five normalized ears equal $d$.
\end{lemma}
\begin{proof}
By \eqref{ear},
\begin{align*}
1-5m(1-m)={}&(x-m)(1-u-m)+(u-m)(1-v-m)\\
 &+(v-m)(1-y-m)+(y-m)(1-2m).
\end{align*}
Every term is nonnegative and the factors multiplying the ear
differences are positive. Since $m<1/2$ and $5d(1-d)=1$, this gives
$m\le d$ with equality forcing all ears equal.

For the first fraction in~\eqref{pivot}, set $D_0=y(1-2m)+m^2$.
Then $D_0\ge m(1-m)>0$, and
\[
 (1-m-u)(1-m-x)-D_0=(v-m)(1-u-y)\ge0.
\]
Use $y/D_0-1/(1-m)=m(y-m)/[D_0(1-m)]$ to obtain
\begin{align*}
 \frac y{1-m-u}
 &\le (1-m-x)\left(\frac1{1-m}+\frac{y-m}{(1-m)^2}\right)\\
 &\le \frac{1-2m}{1-m}-\frac{x-m}{1-m}
      +\frac{(1-2m)(y-m)}{(1-m)^2}.
\end{align*}
Add the reflected inequality with $x,y$ and $u,v$ interchanged.
This proves the estimate. The function $G$ is strictly increasing on
$[0,d]$, since $G'(z)=2(1-4z+2z^2)/(1-z)^2>0$ there.
Finally $1+G(d)=r$.
\end{proof}
Equality of the optimal ratio forces $p=r$. Equal ears determine an
affine-regular pentagon \cite[Section 3]{V}. Conversely the unrestricted
lower bound for that pentagon and the admissible enclosure give equality.
The formal proof checks both implications and affine transport.
\source{Pentagon (\code{pivot\_rigidity}), Geometry (\code{regular\_sharp}),
FiveVertices and SmallCases.}

\newpage
\section{An actual enclosure for small positive surplus}\label{sec:local}
Assume that $S$ has at least six vertices. Choose a maximum-area
pentagon on the vertices of $P$. Its sides can cut off several vertices
at once. The pentagon's own quadrilateral need not enclose these vertices.
This is the geometric difficulty in applying Section~\ref{sec:five}.

Write $R=92196852815/2^{36}$ and $\beta=1.34164$, the latter an exact
decimal. We have $\beta<R<r$. In particular
\[
 9(2^{36})^2-5(92196852815)^2=872939802139>0.
\]
The formal comparison used for $s\le 1/25$ is the following. If $q$
is a lower bound on the areas of all candidate enclosures, then
\begin{equation}\label{alt}
 q\le RH\qquad\text{or}\qquad q\le rF+\beta(H-F).
\end{equation}
The right side of each alternative is strictly smaller than $rH$
since $H>F$. Taking $q=rH$ under the assumption that no strictly
better candidate exists gives a contradiction. No positive uniform
lower bound on $H-F$ is required.

\paragraph{From a box to a choice of supports.}
Here and below, a certificate supplies finite data for checking
inequalities on a region. We describe the link between these data and
the polygon. In the second branch of~\eqref{alt}, order the normalized
pentagon ears starting with a smallest ear, reversing the order when
necessary. The ear identity~\eqref{ear} and the ordering conditions
restrict the feasible points of the subdivision derived from Heddon's
\texttt{zero40.txt}~\cite{HC}. The formal coverage proof checks the
splits and exclusions and counts 757 retained leaves. These leaves cover
a continuum of inputs. They need not all be realized by polygons.

For each pentagon side the proof tracks the area beyond it, normalized
by $F$. These five nonnegative quantities sum to $s$. A candidate
keeps one pivot support and adjusts the other three supports.
At a prescribed sample along a side, the construction selects a line
through extreme vertices by comparing slopes on the two sides of the
sample. A side with no excess area can stay fixed. The resulting directions
are genuine chords. The checked weights give an upper bound
$rF+\beta(H-F)$ for the least of five candidate cost bounds.

\paragraph{From a cost to an area.}
One must also show that the computed bound covers the area at a
shared corner. In local coordinates let the two linear relations be
$h=(1+ka)u-kv$ and $f=(1+\ell b)v-\ell u$, where $u,v$ are signed
coordinates of the intersection displacement. For coefficients $A,B$
put
\[
 D_1=1+ka-kA,\quad D_2=1+\ell b-\ell B,\quad
 Z=A(1+\ell b)-\ell,\quad \Delta=(1+ka)(1+\ell b)-k\ell .
\]
The difference between the allocated and actual corner terms factors as
\begin{align*}
 &\frac{(A-a)h^2}{D_1}+\frac{(B-b)f^2}{D_2}
      -h(v-au)-f(u-bv)\\
 &\hspace{40pt}=\frac{\Delta(Au-v)^2}{D_1Z}
      +\frac{(AB-1)f^2}{D_2Z}.
\end{align*}
Substitution verifies the identity. The placement proof supplies
$D_1,D_2,Z,\Delta>0$ and $AB\ge1$ in this case. Fixed-side cases
have separate formulas. Summing the signed contributions gives the
area bound for a containing quadrilateral, completing~\eqref{alt}.
\source{CoverAtlas, CoverContact, CoverChoice, CoverSquare, CoverAssembly,
PlaceConnect (\code{local\_step}), CoverRoute (\code{comparison}) and PlaceTheorem.}

\newpage
\section{Recovering strictness in the remaining ranges}
The arithmetic theorems used in this section come from the Lean archive
of~\cite{HC}. The changes concern how the geometric bounds enter and
leave those theorems. We give the threshold calculations and identify
the formal steps that use the certificates.

\subsection{A common budget on the middle range}
Let $1/25\le s\le43/200$ and put $c=(25r+R)/26$. A bound of $rH$
alone would allow equality. The five middle intervals instead use
$cH$, where $c<r$. The relevant arithmetic is
\begin{equation}\label{price}
 c(1+s)-(r+Rs)=\frac{(r-R)(25s-1)}{26}\ge0.
\end{equation}
For example, if a positive weight sum $W$ has reference excess at
most $(r-1)W$ and additional cost at most $RsW$, the total including
the base $W$ is at most $c(1+s)W$. Identity~\eqref{price} is useful
even at $s=1/25$, where its right side vanishes. Strictness comes
from $c<r$. The proof checks the weighted bounds and geometric
implications in Lean, including the change to the identity case in
\code{R0Lower.Identity}.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Range of $s$ & Arithmetic root within \code{VighChord} & Conclusion\\
\midrule
$[1/25,1/10]$ & \code{R0Lower.E040\_100} & $\chq(P)\le cH$\\
$[1/10,9/50]$ & \code{R0Lower.H100\_180} & $\chq(P)\le cH$\\
$[9/50,19/100]$ & \code{R0Lower.S180\_190} & $\chq(P)\le cH$\\
$[19/100,1/5]$ & \code{R0Lower.S190\_200} & $\chq(P)\le cH$\\
$[1/5,43/200]$ & \code{R0Final.Band200\_215.JointSealed} & $\chq(P)\le cH$\\
$[43/200,\infty)$ & \code{R0Whole215.Certificate} & $\chq(P)<rH$\\
\bottomrule
\end{tabular}
\end{center}
\noindent The conclusions use the corresponding geometric proofs.
For the first five ranges, \code{Transfer.middle} gives feasibility
of the common budget, which is stronger than the displayed bound on
the infimum.

\subsection{A closed lower bound in the large-surplus argument}
Suppose $s\ge43/200$, or equivalently $1-F/H\ge43/243$. To rule
out equality we assume that every feasible budget is at least $rH$.
Let $M$ be the maximum area of a quadrilateral spanned by vertices.
The feasible budget $H^2/M$ gives $rH\le H^2/M$, hence $rM\le H$.
Consequently every feasible $u$ satisfies $(9/5)M=r^2M\le rH\le u$.
The weak inequality is essential here.
For example, suppose every feasible $u$ satisfies $A\le u$, and a
previous lemma gives $t\le B$ whenever $t<u$ for every feasible $u$.
Then $A\le B$, since otherwise $(A+B)/2$ contradicts the lemma.
This is the step \code{closed\_axial} in \code{R0Lower.WallScale}.

After minimum-perimeter normalization to perimeter $2\pi$ and translation,
write $H'$ for the new area, $t=H'/\pi$ and $D=1-t$. The last
certificate treats $D$, a different variable from $s$. The geometric
reduction places a putative failure in the 82 intervals covering
$[1/20,1/2]$. In an interval with right endpoint $D_+$ put
$a_0=1-D_+$. Since $a_0\le t$ and $4C<r\pi$ for
$C=10537222/10^7$, we have
\[
 4Ca_0\le4Ct<r\pi t=rH'.
\]
Thus the budget $4Ca_0$ is infeasible. This strict step allows the
angular estimates and the certified exclusions to contradict the
assumed failure. The final theorem \code{Transfer.high} produces a
strictly smaller enclosure. Together with Sections~\ref{sec:five}
and~\ref{sec:local} this proves Theorem~\ref{thm:main}.
\source{JoinPeak, VighChord.Transfer, R0Whole215.SignedFrame
(\code{AtSlab.cannot}), StrictLink and Finish.}

\newpage
\section{What was checked}
The mathematical argument above is a guide to the formal proof.
The accompanying artifact contains the local Lean sources, the changes
to Heddon's release, the pinned dependency information, build scripts
and verification records. The geometric and numerical implications are
checked together. No output of a separate numerical executable is an
assumption of the final theorem.

\paragraph{The statement to inspect.}
In \code{FinalM}, the theorem \code{VighEquality.sharp\_chord\_bound}
takes the cardinality condition and convex position as its only
hypotheses on the finite set. The definitions are expanded in
\code{GoalM}. In particular, the predicate for a regular image uses
an affine equivalence. The proof connects half-plane descriptions
with ordered enclosures, checks the area conventions in the two
coordinate systems, and translates the classification back to the
original vertex set.

Two accompanying theorems show that equality forces exactly five
vertices and that the regular pentagon in the unit circle attains
equality. The file \code{Reader.lean} invokes the final
theorem to derive strictness for six or more vertices. It is a usage
example outside the module counts below.

\paragraph{Inputs and audit.}
The build used Lean 4.37.1 with the mathlib revision pinned
by~\cite{HC}. The project sources in the dependency closures of the
six arithmetic roots in Section~5 match the corresponding sources
in Heddon's v1.0.0 archive byte for byte. This comparison concerns
those inputs. The full artifact includes modified geometric proofs,
local certificate data, and additional modules for the equality argument.
The patch marks each changed upstream file.

\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
Target, including its project dependencies & Distinct modules\\
\midrule
Main assembly (\code{Finish}) & 12,362\\
Explicit statement and attainment (\code{FinalM}) & 12,365\\
Second assembly (\code{ViaTailM}) & 12,385\\
Union of all three targets & 12,391\\
\bottomrule
\end{tabular}
\end{center}
The second assembly joins a prefix of 44 intervals to a suffix of
38, with the common endpoint $41/400$ in the variable $D$.
It shares 12,359 modules with \code{Finish}. This provides a check
of the interval assembly using the same numerical inputs.

The audit compared source and object hashes, compilation status and
dependency order. The final theorem depends only on the standard
axioms \code{propext}, \code{Classical.choice} and \code{Quot.sound}.
Eight selected modules were replayed with \code{leanchecker} against
compiled imports. A separate restoration reproduced the 12,391 source
files. This reports an incremental Lean build and targeted replays.
A fresh replay of the entire dependency graph and a second-kernel
check of this extension remain outside the reported verification.

\paragraph{Reproducibility.}
The companion archive is \artifactname{}~\cite{A}. The original Lean
archive~\cite{HC} is required separately. The README gives the
restoration and verification commands, and the evidence directory
contains the statement and axiom reports. The SHA-256 of the companion
archive is
\begin{center}\footnotesize\proofhash\end{center}

\newpage
\section*{Scope and research process}
The theorem concerns a polygon specified by its true vertices. Adding
arbitrary interior or collinear points to the list could change the
allowed chord directions. The equality condition classifies the enclosed
polygon. It does not assert that an optimal enclosing quadrilateral is
unique. The general convex-body problem has different admissible
directions and is treated separately in~\cite{F,L}.

\paragraph{Attribution.}
The sharp inequalities, certificate witnesses and upstream Lean
development are due to Chris Heddon~\cite{H,HC}. This proof uses
Heddon's small-surplus subdivision and numerical data as well as
the six arithmetic inputs described in Section~5. The accompanying
source records the changes to the geometric arguments. The related
work of Jiaren Lyu~\cite{L} came to our attention after the local
check of the chord classification. Neither a stability theorem nor
a claim to have obtained the first proof is part of this article.

\paragraph{Use of AI.}
Yoshiki Fukuoka directed the investigation and selected the goal of
settling the equality case in Lean. OpenAI Codex was used extensively
to develop the mathematical arguments, write and test the Lean
formalization, adapt and check certificates, survey related work,
and prepare the manuscript and diagram. The formal checks apply to
the encoded propositions. They do not establish historical priority
or certify the informal exposition. This manuscript is a preprint.

\end{document}